\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=28mm]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\wt}{wt}
\begin{document}
\title[Counting minimal zero-sum sequences]{Counting minimal zero-sum sequences over finite abelian groups}
\author{Wenkai Yang}
\address{Center for Combinatorics\\
Nankai University\\
Tianjin 300071, P.R. China}
\email{9820250116@nankai.edu.cn}
\date{}
\subjclass[2020]{Primary 11B75; Secondary 11P82, 20K01}
\renewcommand{\keywordsname}{Keywords}
\keywords{Minimal zero-sum sequences, finite abelian groups, cyclic groups, linear congruences, colored partitions, subsequence sums}

\begin{abstract}
Let $L(G)$ denote the number of unordered minimal zero-sum sequences over $G\setminus\{0\}$, where $G$ is a finite abelian group of order $n$, and let $p(n)$ denote the partition function.
For every $A>0$, we obtain an asymptotic expansion of $L(G)$ in finite differences of colored partition functions associated with the cyclic quotients of $G$, with error $O_A(n^{-A}p(n))$ uniform in $G$.
In the cyclic case $L(n)=L(C_n)$, this expansion answers all four questions posed by Pommerening in 2018.
We prove all three proposed upper bounds, including $L(n)=O(np(n))$.
For all sufficiently large $n$, the inequality $L(n)\ge np(n)$ holds if and only if $n$ is a prime or the square of a prime.
We strengthen Conjecture~26 of Finklea, Moore, Ponomarenko and Turner by proving that the upper and lower limits of $(L(n+1)-L(n))/(np(n))$ are $1$ and $-1$.
\end{abstract}
\maketitle

\section{Introduction}

Let $G$ be a finite abelian group of order $n\ge2$.
We consider unordered sequences over $G$ with repetitions allowed.
A nonempty sequence is a minimal zero-sum sequence if its sum is zero and every nonempty proper subsequence has nonzero sum.
Let $L(G)$ denote the number of minimal zero-sum sequences over $G\setminus\{0\}$ and let $L(n)=L(C_n)$.
We obtain an asymptotic expansion of $L(G)$ to arbitrary precision on the scale of the partition function $p(n)$.

For $C_n=\langle g\rangle$, let $x_j$ denote the multiplicity of $jg$.
Then $L(n)$ counts the indecomposable solutions of $\sum_{j=1}^{n-1}jx_j\equiv0\pmod n$, that is, the nonzero nonnegative integer solutions which are not sums of two such solutions.
In their 1987 paper on invariants of binary forms, Dixmier, Erd\H{o}s and Nicolas \cite[Section~3 and Lemma~8]{DEN} denoted $L(n)$ by $F(n)$ and proved that $L(n)\gg\sqrt n\,p(n)/(\log n\log\log n)$.
Kadish \cite[Proposition~5.1]{Kad} obtained the upper bound $\exp(O(\sqrt n\log n))$ for the number of indecomposable invariant monomials for the weights $1,\ldots,n,-n$.
This number is $L(n)+1$, since the exponent of the variable of weight $-n$ is determined by the positive weights and the only additional monomial pairs the weights $n$ and $-n$.

Exact formulas for long sequences account for only a small part of $L(n)$.
For $\lceil n/2\rceil+1\le\ell\le n$, Harris and Wehlau \cite[Section~5 and Proposition~6.3]{HW} counted $\varphi(n)p(n-\ell)$ sequences of length $\ell$ for which $\sum_{j=1}^{n-1}jx_j=n$ for some generator $g$, where $\varphi$ is Euler's function.
Ponomarenko \cite[Theorem~4.3]{Pon} obtained the same count for all minimal zero-sum sequences of length $\ell$ when $n\ge10$ and $2n/3<\ell\le n$.
For $n\ge3$ and $\lfloor n/2\rfloor+2\le\ell\le n$, Cziszter, Domokos and Geroldinger \cite[Corollary~3.17]{CDG} obtained $\varphi(n)$ times the number of partitions of $n$ into $\ell$ parts.
Subtracting one from each part and discarding zeros yields all $p(n-\ell)$ partitions of $n-\ell$ exactly once, since $n-\ell<\ell$.
By the Hardy--Ramanujan formula \cite{HR}, the total count in this range is at most $n^2p(\lfloor n/2\rfloor)=o(p(n))$.
Yet a single generator $g$ yields $p(n)-1$ distinct minimal zero-sum sequences by replacing each part $j$ by $jg$ in every partition of $n$ except the one-part partition.

In the 2018 version of his paper on linear congruences, Pommerening \cite[p.~21]{Pomm} asked the following four questions.
\begin{enumerate}
\item Is $L(n)\ge np(n)$ for all $n>30$?
\item Do there exist positive constants $A$ and $B$ such that $L(n)\le A\exp(B\sqrt n)$ for all $n\ge 2$?
\item Does there exist a positive constant $A$ such that $L(n)\le Anp(n)$ for all $n\ge 2$?
\item Does there exist a polynomial $F$ such that $L(n)\le F(n)p(n)$ for all $n\ge 2$?
\end{enumerate}

Question~2 concerns a special case of the problem of Diaconis, Graham and Sturmfels \cite[Section~2, p.~180]{DGS} on primitive partition identities.
For $1\le a_i<n$, the sequence with elements $a_1g,\ldots,a_\ell g$ is minimal zero-sum precisely when $a_1+\ldots+a_\ell=kn$ for some positive integer $k$ and no nonempty proper subsum is a multiple of $n$.
Thus $L(n)$ counts the primitive identities with all parts on one side equal to $n$ and all parts on the other side smaller than $n$.
The proposed bound $\exp(O(\sqrt n))$ for all primitive identities with parts at most $n$ would imply the bound in Question~2.

In their 2005 preprint, Finklea, Moore, Ponomarenko and Turner \cite[Conjectures~25 and~26]{FMPT05} stated two conjectures on $L(G)$.
Their count includes the one-element sequence $0$ and hence equals $L(G)+1$.
For groups $G_1,G_2$ of the same order and ranks $r_1\le r_2$, Conjecture~25 asserts that $L(G_1)\ge L(G_2)$.
Yang and Zhao \cite[Theorem~1.2]{YZ} disproved this conjecture by showing that $(L(G_2)+1)/(L(G_1)+1)$ can be arbitrarily large for every prescribed rank difference $r_2-r_1>0$.
Conjecture~26 asserts that $\limsup_{n\to\infty}\delta(n)=+\infty$ and $\liminf_{n\to\infty}\delta(n)=-\infty$, where $\delta(n)=L(n+1)-L(n)$.

The cyclic quotients of $G$ determine which partition functions enter the expansion of $L(G)$.
Let $p_h(s)$ denote the number of partitions of $s$ in $h$ colors, with parts of the same size and color indistinguishable.
Thus $p_1(s)=p(s)$ and $p_h(0)=1$, and we set $p_h(s)=0$ for $s<0$.
Let $\nabla f(s)=f(s)-f(s-1)$ and $\nabla^0 f=f$.
For $H\le G$ with $G/H$ cyclic, let $h=|H|$ and $q=[G:H]$.
For a generator $g+H$ of $G/H$, the $h$ colors of a part of size $j$ correspond to the elements of $jg+H$.

For every $A>0$, Theorem~\ref{th:expansion} with $k=\lceil4A+4\rceil$ yields
\[
 L(G)=\sum_{\substack{H\le G,\ G/H\ {\rm cyclic}\\r\ge0,\ h+2r<4A+5}}
 \frac{\varphi(q)}h\, b_r(H)\nabla^r p_h(q)
 +O_A\bigl(n^{-A}p(n)\bigr),
\]
uniformly over the abelian groups of order $n$.
The integers $b_r(H)$ depend only on $r$ and the isomorphism type of $H$ and are determined by the finite sums in \eqref{eq:local} and \eqref{eq:br}.
This is an absolute error estimate on the scale of $p(n)$.
For example, if $G=C_2^s$, then $q\le2$ and $h\ge n/2$, so for each $A$ the sum is empty for all sufficiently large $s$.
Proposition~\ref{prop:exp} estimates $\log L(G)$ in terms of the exponent $\exp(G)$ for all $G$.
When $n/\exp(G)$ is bounded, Corollary~\ref{cor:exponent} also determines $L(G)$ up to a relative error tending to zero.

Let $Z(H)$ count the sequences over $H$ with no nonempty zero-sum subsequence, including the empty sequence.
Since $b_0(H)=Z(H)$ and $b_1(H)=h$, the expansion with error $O(p(n))$ takes the following form, where $\epsilon_1=\epsilon_2=1$ and $\epsilon_h=0$ for $h\ge3$.

\begin{theorem}\label{th:count}
Uniformly over all finite abelian groups $G$ of order $n$, as $n\to\infty$,
\begin{equation}\label{eq:group}
 L(G)=\sum_{\substack{H\le G,\ h\le4\\ G/H\ {\rm cyclic}}}
 \frac{Z(H)}{h}\,\varphi(q)p_h(q+\epsilon_h)+O(p(n)).
\end{equation}
In particular, for $G=C_n$,
\begin{equation}\label{eq:four}
 L(n)=\sum_{\substack{h\mid n\\h\le2}}\varphi(n/h)p_h(n/h+1)
 +\sum_{\substack{h\mid n\\3\le h\le4}}c_h\varphi(n/h)p_h(n/h)+O(p(n)),
\end{equation}
where $c_3=5/3$ and $c_4=5/2$.
\end{theorem}

For even $n$, the contribution from $h=2$ exceeds the error in \eqref{eq:main}, since $\varphi(n/2)p_2(n/2)\gg n^{5/8}p(n)$.
For Pommerening's questions we use
\begin{equation}\label{eq:main}
 L(n)=\sum_{\substack{h\mid n\\ h\le 2}}\varphi(n/h)p_h(n/h)+O\bigl(\sqrt n\,p(n)\bigr)
\end{equation}
for all $n$, and
\begin{equation}\label{eq:shift}
 L(n)=\varphi(n)p(n+1)+O(p(n))
\end{equation}
for $\gcd(n,6)=1$.
The shift from $n$ to $n+1$ in \eqref{eq:shift} distinguishes the square of a prime from a product of two distinct primes.
Indeed, Rademacher's series yields $\sqrt n\,(p(n+1)/p(n)-1)\to\pi/\sqrt6$ (Lemma~\ref{lem:ratio}), whereas $(n-\varphi(n))/\sqrt n$ equals $1$ for a prime square and is at least $2-1/\sqrt n$ for a product of two distinct primes, so $1<\pi/\sqrt6<2$ determines the sign of $L(n)-np(n)$ in these two cases for sufficiently large $n$.

\begin{corollary}\label{cor:answers}
For all sufficiently large integers $n$, we have $L(n)>np(n)$ if $n$ is a prime or the square of a prime, and $L(n)<np(n)$ otherwise.
Moreover, $L(n)=O(np(n))$, and the smallest admissible value of $B$ in Question~2 is $\pi\sqrt{2/3}$.
\end{corollary}

Thus Question~1 has a negative answer and Questions~2--4 have positive answers, with a linear polynomial in Question~4.
The error in \eqref{eq:four} is best possible with the displayed summands unchanged, as we show in Section~\ref{sec:comparison}.

By the invariant factor decomposition, the minimum order of a subgroup $H$ with $G/H$ cyclic is $n/\exp(G)$.
Corollary~\ref{cor:exponent} compares $L(G)$ for groups of the same order and different exponents when this minimum is bounded for the group of larger exponent.
This proves Conjecture~25 for cyclic $G_1$ of sufficiently large order.
For consecutive orders, we obtain the following stronger form of Conjecture~26.

\begin{corollary}\label{cor:comparison}
For all sufficiently large $n$, the unique abelian group of order $n$ maximizing $L(G)$ is $C_n$, up to isomorphism.
For every prime $p$ there exists an integer $n_0(p)$ such that, if $n\ge n_0(p)$ and $p$ is the smallest prime whose square divides $n$, then $C_p\oplus C_{n/p}$ is the unique maximizer among noncyclic abelian groups of order $n$, up to isomorphism.

For $\delta(n)=L(n+1)-L(n)$ we have
\[
 \limsup_{n\to\infty}\frac{\delta(n)}{np(n)}=1
 \qquad\text{and}\qquad
 \liminf_{n\to\infty}\frac{\delta(n)}{np(n)}=-1.
\]
\end{corollary}

The proof of the expansion uses two counts.
Adapting Liu's argument for zero-sum free sets \cite[Sections~8--10]{Liu}, we first assign small integer weights in a cyclic quotient to a large subsequence.
The first count excludes sequences for which too many small colored parts are absent.
Two representations of each element in a range of cosets then allow us to recover integer weights for the whole sequence.
In the second count the sequence determines both the subgroup and the quotient generator apart from a negligible exceptional family.
Once the total sum is zero, the test for minimality involves only the small parts and determines the integers $b_r(H)$.
The finite counts in Section~\ref{sec:finite} include a correction to Table~2 of \cite{FMPT} at $n=57$.

\section{Preliminaries}\label{sec:prelim}

For a sequence $S$ over a finite abelian group $G$, let $|S|$, $\supp(S)$ and $\sigma(S)$ denote its length, its support and its sum.
Let $\mathsf v_g(S)$ denote the multiplicity of $g$ in $S$.
For $T\mid S$, the sequence $ST^{-1}$ is obtained by removing the elements of $T$ from $S$ according to their multiplicities.
Let
\[
 \Sigma(S)=\{\sigma(T):T\mid S,\ |T|>0\}
 \quad\text{and}\quad \Sigma_0(S)=\Sigma(S)\cup\{0\}.
\]
We say that $S$ is zero-sum free if $0\notin\Sigma(S)$.
In this case $|S|<|G|$, since two equal partial sums in any ordering of $S$, including the empty sum, would yield a nonempty zero-sum subsequence.
For a subset of $G$, we use the same notation for the sequence in which each element of the subset has multiplicity one.

We shall count the generators of all cyclic quotients together.
In fact,
\begin{equation}\label{eq:characters}
 \sum_{\substack{H\le G\\G/H\ {\rm cyclic}}}\varphi([G:H])=n.
\end{equation}
By the decomposition of $G$ into cyclic groups, there are $n$ homomorphisms from $G$ to the multiplicative group of nonzero complex numbers, since a generator of a cyclic summand of order $s$ can be mapped to any of the $s$th roots of unity.
Each image is cyclic since it lies in the group of $n$th roots of unity, and the homomorphisms with kernel $H$ correspond to the embeddings of $G/H$ into this multiplicative group.
For $G/H$ cyclic of order $q$ there are $\varphi(q)$ such embeddings, according to the primitive $q$th root assigned to a generator.

For a positive integer $k$, let $f(k)$ be the minimum of $|\Sigma(A)|$ over all zero-sum free sets $A$ of cardinality $k$ in finite abelian groups.
Gao, Li, Peng and Sun \cite[Theorem~1.2]{GLPS} proved that $f(6)=19$.
Peng, Hui, Li and Sun \cite[p.~645]{PHLS} proved that $f(k)\ge 3k$ for $k\ge6$.
For all sufficiently large $k$, Liu \cite[Theorem~1]{Liu} and Han, Liu and Zhong \cite[Theorem~1.1]{HLZ} obtained $f(k)=\lfloor k^2/2\rfloor+1$.
We shall use the following bound of Gao, Huang, Hui, Li, Liu and Peng.

\begin{lemma}\label{lem:sum}
\cite[Theorem~1.1]{GHHLLP}
For every positive integer $k$, we have $f(k)\ge k^2/6$.
\end{lemma}

If $S$ is a zero-sum free sequence over a finite abelian group $H$ of order $h$, then $\supp(S)$ is zero-sum free.
For $S$ nonempty, Lemma~\ref{lem:sum} yields $|\supp(S)|^2/6\le|\Sigma(\supp(S))|\le h-1$.
Since $\mathsf v_y(S)<\ord(y)\le h$ for each $y\in H$, counting the possible supports and multiplicities yields
\begin{equation}\label{eq:kernel}
  Z(H)\le\sum_{0\le j\le\sqrt{6(h-1)}}\binom hj h^j
 =\exp\bigl(O(\sqrt h\log(2h))\bigr).
\end{equation}

For a nonempty subset $A$ of an abelian group, let $mA$ denote the set of sums of $m$ elements of $A$, with repetitions allowed.
In the case $d=2$ of the theorem of Tao and Vu \cite[Theorem~1.21]{TV}, the symmetric coset progression has rank at most one.
Its underlying set has the form $Q$ below, with $w=0$ in rank zero.

\begin{lemma}\label{lem:tv}
There exist an absolute constant $c_0>0$ and a positive integer $c_1$ with the following property.
Let $A$ be a finite nonempty subset of an abelian group $G_1$ and let $m$ be a positive integer such that $m^2|A|\ge c_0|mA|$.
Then there exist a subgroup $H$ of $G_1$, elements $x,x',g\in G_1$ and an integer $w\ge0$ such that
\[
 x+Q\subseteq mA\subseteq x'+c_1Q,
 \qquad Q=H+\{jg:-w\le j\le w\}.
\]
\end{lemma}

Let $a=\pi/\sqrt6$.
We use the Hardy--Ramanujan formula \cite{HR} and a ratio estimate for neighboring partition numbers.
The ratio estimate will distinguish squares of primes from products of two distinct primes.

\begin{lemma}\label{lem:ratio}
For positive integers $s$ tending to infinity,
\[
 p(s)\sim\frac{e^{2a\sqrt s}}{4\sqrt3\,s}
 \qquad\text{and}\qquad
 \frac{p(s+1)}{p(s)}=1+\frac{a}{\sqrt s}+O(s^{-1}).
\]
\end{lemma}
\begin{proof}
For $x=s-1/24$, Rademacher's series \cite{Rad} in the notation of the NIST Digital Library of Mathematical Functions, formulas (27.14.9)--(27.14.10), is
\[
 p(s)=\frac{1}{\pi\sqrt2}\sum_{k\ge1}\sqrt k\,A_k(s)
 \frac{d}{dx}\frac{\sinh(2a\sqrt{x}/k)}{\sqrt x},
 \qquad A_1(s)=1,\quad |A_k(s)|\le k.
\]
Indeed, $A_k(s)$ is a sum of at most $k$ complex numbers of modulus one.
For $v=2a\sqrt x/k$, the derivative is $(v\cosh v-\sinh v)/(2x^{3/2})$.
Since $v\cosh v-\sinh v=\int_0^v y\sinh y\,dy\le v^3e^v/3$, the sum over $k\ge2$ is $O(e^{a\sqrt x}\sum_{k\ge2}k^{-3/2})$.
Expanding the summand for $k=1$, we obtain
\[
 p(s)=\frac{e^{2a\sqrt x}}{4\sqrt3\,x}
 \left(1-\frac1{2a\sqrt x}+O(x^{-1})\right).
\]
When $s$ is replaced by $s+1$, the ratio of the two factors in parentheses is $1+O(x^{-1})$, since $1/\sqrt{x+1}-1/\sqrt x=O(x^{-3/2})$.
Thus
\[
 \frac{p(s+1)}{p(s)}
 =\frac{x}{x+1}\exp\bigl(2a(\sqrt{x+1}-\sqrt x)\bigr)(1+O(x^{-1}))
 =1+\frac{a}{\sqrt s}+O(s^{-1}).
\]
\end{proof}

Let $P(x)=\prod_{j\ge1}(1-x^j)^{-1}$ for $0<x<1$, so that $P(x)^h=\sum_{s\ge0}p_h(s)x^s$.
For $u>0$, expanding the logarithm yields $\log P(e^{-u})=\sum_{j\ge1}1/(j(e^{uj}-1))$.
For $y>0$, $e^y\ge1+y+y^2/2$ implies $1/y-1/(e^y-1)\ge1/(2+y)$.
Since $\sum_{j\ge1}j^{-2}=a^2$ and $1/(t(2+ut))$ decreases for $t>0$, we obtain
\begin{equation}\label{eq:euler}
 \frac{a^2}{u}-\log P(e^{-u})
 \ge\sum_{j\ge1}\frac{1}{j(2+uj)}
 \ge\int_1^\infty\frac{dt}{t(2+ut)}
 =\frac12\log(1+2/u).
\end{equation}
Thus $P(e^{-u})\le\sqrt{u/(u+2)}\,e^{a^2/u}$.
For $s>0$, the choice $u=a\sqrt{h/s}$ in $p_h(s)\le e^{us}P(e^{-u})^h$ yields
\begin{equation}\label{eq:crude}
 p_h(s)\le e^{2a\sqrt{hs}}.
\end{equation}
This also holds for $s=0$.

\begin{lemma}\label{lem:color}
Let $h\mid n$, $q=n/h$ and $u=ah/\sqrt n$.
If $u\le 1$ and $d$ is a nonnegative integer with $ud\le1$, then
\[
 p_h(q+d)\ll p(n)h^2\left(\frac{u}{u+2}\right)^{(h-1)/2}
\]
with an absolute implied constant.

For integers $h\ge1$ and $r\ge0$, as $n\to\infty$ through multiples of $h$, we have
\begin{equation}\label{eq:difference}
 |\nabla^r p_h(q+v)|\ll_{h,r,v} n^{-(h-1+2r)/4}p(n)
\end{equation}
for each integer $v$, where $\nabla^0 p_h=p_h$.
\end{lemma}
\begin{proof}
For $0<u\le1$ we first show that $\sup_{s\ge0}p(s)e^{-us}\ll u^2e^{a^2/u}$.
By Lemma~\ref{lem:ratio}, $p(s)e^{-us}\ll (s+1)^{-1}\exp(a^2/u-u(\sqrt s-a/u)^2)$.
If $s\ge a^2/(4u^2)$, then $(s+1)^{-1}\ll u^2$.
Otherwise $u(\sqrt s-a/u)^2\ge a^2/(4u)$ and $e^{-a^2/(4u)}\ll u^2$.

For a partition of weight $w\le q+d$ in the other $h-1$ colors, the first color has $p(q+d-w)$ choices.
Bounding $p(q+d-w)e^{-u(q+d-w)}$ by this supremum and summing over the other colors, we obtain from \eqref{eq:euler}
\[
 p_h(q+d)\le e^{u(q+d)}
 \Big(\sup_{s\ge0}p(s)e^{-us}\Big) P(e^{-u})^{h-1}
 \ll p(n)h^2\left(\frac{u}{u+2}\right)^{(h-1)/2},
\]
since $ud\le1$, $uq+ha^2/u=2a\sqrt n$ and $nu^2=a^2h^2$.
For $h=1$ the partition in the other colors is empty.

We next bound the differences by counting partitions with prescribed parts absent.
For a power series or Laurent series $F$ at zero we use $[x^s]F(x)$ for the number multiplying $x^s$.
Since $\nabla^r p_h(q+v)=[x^{q+v}](1-x)^r P(x)^h$, we use
\[
 (1-x)^r=\prod_{i=1}^r\big((1-x^{2i+1})-x(1-x^{2i})\big).
\]
After multiplication by $P(x)^h$, each of the $2^r$ summands, apart from a sign and a power of $x$, counts partitions with $r$ distinct sizes $j_1,\ldots,j_r$ forbidden in the first color.
It suffices to bound the number of such partitions of $q+v'$ for $v-r\le v'\le v$.
Let $\ell=\lfloor\sqrt n\rfloor$ and $j_0=2r+2$.
For each tuple of integers $0\le i_1,\ldots,i_r\le\ell$, we adjoin in the first color $j_0 i_s$ parts of size $j_s$ for $1\le s\le r$ and $\sum_{s=1}^r j_s(\ell-i_s)$ parts of size $j_0$.
The new multiplicities of the forbidden sizes determine the tuple, and removing all the additions recovers the partition.
Thus the number is at most
\[
 (\ell+1)^{-r}p_h\Big(q+v'+j_0\ell\sum_{s=1}^r j_s\Big).
\]
For the argument $q'$ of $p_h$ in this expression, $n'=hq'=n+O_{h,r,v}(\sqrt n)$.
The bound just proved with $n'$ in place of $n$ and $d=0$, together with $p(n')\ll_{h,r,v}p(n)$ by Lemma~\ref{lem:ratio}, proves \eqref{eq:difference}.
\end{proof}

\section{Subsequence sums in a cyclic quotient}\label{sec:structure}

Throughout Sections~\ref{sec:structure}--\ref{sec:count}, $G$ is a finite abelian group of order $n$ and $n$ is sufficiently large.
Let $m=\lceil n^{1/3}\rceil$.
The two greedy constructions and the interval of cosets in the next proof follow Liu \cite[Section~8, (8.1)--(8.2)]{Liu}.
For sequences with repetitions we use the support of the remaining sequence and repeat the construction in the subgroup it generates whenever this subgroup is proper.
All sums of weights of elements of a sequence are counted with multiplicities.

\begin{lemma}\label{lem:structure}
Let $T$ be a zero-sum free sequence over $G$.
There is a subsequence $U\mid T$ with $|U|=O(m\log^2 n)$ such that either $|\supp(TU^{-1})|\le m\log^2 n$ or the following assertions hold.
There are subgroups $H<G_1\le G$ and an element $g\in G_1$ such that $G_1/H=\langle g+H\rangle$ has order $q>m$.
The sequence $TU^{-1}$ is over $G_1$ and there is a function $z\colon\supp(TU^{-1})\to\mathbb Z$ such that
\[
 y\in z(y)g+H,\quad |z(y)|<q/m\quad(y\mid TU^{-1}),
 \qquad \sum_{y\mid TU^{-1}}|z(y)|<q.
\]
\end{lemma}
\begin{proof}
Let $c_0,c_1$ be as in Lemma~\ref{lem:tv}.
Let $b_0>10(c_1+1)$ be an integer and $0<\eta<1/(100b_0)$ an absolute constant.
For a nonempty subset $X$ of $G$ and $y\in G$, let
\[
 \delta_X(y)=\frac{|(X+y)\setminus X|}{|X|}.
\]
Translation preserves cardinality, whence $\delta_X(-y)=\delta_X(y)$.
Comparing $X+y+z$ with $X+z$ and then with $X$ yields $\delta_X(y+z)\le\delta_X(y)+\delta_X(z)$.

First we construct two disjoint subsequences and determine the subgroup generated by the remaining elements.
Initially $U$ is empty, $V=T$ and $G_1=G$.
At the beginning of each round $T=UV$ and $V$ is a sequence over $G_1$.
If $|\supp(V)|\le m\log^2 n$, we stop with $TU^{-1}=V$.
Suppose that $|\supp(V)|>m\log^2 n$.
Starting with the empty sequence $U_1$ and $X=\{0\}$, we append an element $y\mid VU_1^{-1}$ to $U_1$ whenever $\delta_X(y)>\eta/m$ and replace $X$ by $X\cup(X+y)$.
Throughout this construction $X=\Sigma_0(U_1)$.
At each addition $|X|$ increases by a factor greater than $1+\eta/m$.
Thus $(1+\eta/m)^{|U_1|}\le n$ and $|U_1|=O(m\log n)$.
Starting anew with $\{0\}$ and the sequence $VU_1^{-1}$, we obtain $U_2\mid VU_1^{-1}$ with $|U_2|=O(m\log n)$.
Let
\[
 R=V(U_1U_2)^{-1},\qquad X_i=\Sigma_0(U_i)\quad (i=1,2),
 \qquad A=\{0\}\cup\supp(R).
\]
Since $R\mid VU_1^{-1}$ and $R=V(U_1U_2)^{-1}$, each $y\mid R$ was present when each of the two constructions stopped.
Consequently $\delta_{X_i}(y)\le\eta/m$ for $y\in A$ and $i=1,2$.

We replace $U$ by $UU_1U_2$, so $T=UR$.
If $\langle A\rangle<G_1$, the next round starts with $V=R$ and $G_1=\langle A\rangle$.
Each such replacement reduces the group order by a factor of at least two.
There are at most $1+\lfloor\log_2 n\rfloor$ rounds, so the length of $U$ is $O(m\log^2 n)$.
This proves the first alternative if we stop with small support.
Otherwise in the last round we have $\langle A\rangle=G_1$ and
\[
 |A|\ge 1+|\supp(V)|-|U_1|-|U_2|>m\log^2 n/2,
\]
since $|U_1|+|U_2|=O(m\log n)$.

Next we show that $X_1+X_2$ contains an interval of full cosets of a subgroup of $G_1$.
Since $|mA|\le |G_1|\le n$ and $m\ge n^{1/3}$, we have $m^2|A|/|mA|\ge(\log n)^2/2\ge c_0$.
By Lemma~\ref{lem:tv} in $G_1$, there are $H,g,w,Q$ and $x,x'$ with $x+Q\subseteq mA\subseteq x'+c_1Q$.
Let $B=b_0Q$.
From $0\in Q$ and $x+Q\subseteq mA$ we obtain $Q\subseteq mA-mA$.
Since $0\in A$, we have $A\subseteq mA$ and $-x'\in c_1Q$.
Thus $Q=-Q$ implies $mA\subseteq 2c_1Q$.
In particular, $\langle Q\rangle=G_1$.
Every $z\in B$ is a sum of $b_0$ differences of elements of $mA$.
By subadditivity and symmetry of $\delta_{X_i}$, we have $\delta_{X_i}(z)\le 2b_0m(\eta/m)=2b_0\eta<0.02$.
Counting the pairs $(v,z)\in X_i\times B$ with $v+z\in X_i$ yields
\[
 \sum_{v\in X_i}|(v+B)\cap X_i|
 =\sum_{z\in B}|(X_i+z)\cap X_i|>0.98|B||X_i|.
\]
For $i=1,2$ there is a $v_i\in X_i$ with $|(v_i+B)\cap X_i|>0.98|B|$.
If $B=G_1$, then $|X_1|+|X_2|>|G_1|$.
Thus $X_1$ intersects $y-X_2$ for every $y\in G_1$, so $X_1+X_2=G_1$.
Since $|A|>1$, there is a $y\mid R$.
A subsequence of $U_1U_2$ with sum $-y$ would contradict the zero-sum freeness of $V$.
Hence $B\ne G_1$.
If $w=0$, then $B=Q=H=\langle Q\rangle=G_1$.
Thus $w\ge1$, $H<G_1$ and $G_1/H=\langle g+H\rangle$.
Let $h=|H|$ and $q=|G_1|/h$.
Since any $q$ consecutive multiples of $g+H$ exhaust the quotient, we have
\[
 B=\bigcup_{j=-b_0w}^{b_0w}(jg+H),\qquad q>2b_0w+1.
\]
For $z\in jg+H$ with $|j|\le b_0w$, there are $2b_0w+1-|j|$ integers $i$ with $|i|,|j-i|\le b_0w$.
These $i$ correspond to distinct cosets by $q>2b_0w+1$.
Thus at least $(b_0w+1)h>|B|/2$ elements $y\in B$ satisfy $z-y\in B$.
Among these $y$, fewer than $0.02|B|$ fail $v_1+y\in X_1$, and fewer than $0.02|B|$ fail $v_2+z-y\in X_2$ since $y\mapsto z-y$ is injective.
Consequently,
\[
 v_1+v_2+B\subseteq X_1+X_2=\Sigma_0(U_1U_2).
\]

We now bound the integer representatives of the elements of $R$.
For each $y\mid R$ there is a unique integer $z(y)$ with $|z(y)|\le2c_1w$ and $y\in z(y)g+H$, since $A\subseteq 2c_1Q$ and $q>4c_1w$.
In fact, $m|z(y)|\le 2c_1w$.
Otherwise the smallest $j$ with $j|z(y)|>2c_1w$ would satisfy
\[
 j\le m,\qquad 2c_1w<j|z(y)|\le4c_1w<q-2c_1w.
\]
Neither $jz(y)$ nor any integer congruent to it modulo $q$ then belongs to $[-2c_1w,2c_1w]$.
This contradicts $jy\in mA\subseteq 2c_1Q$, since $mA$ allows repetitions and $0\in A$.
Since $\langle A\rangle=G_1$ and $H<G_1$, some $y\mid R$ has $z(y)\ne0$.
Thus $m\le2c_1w<q$ and $|z(y)|\le 2c_1w/m<q/m$ for every $y\mid R$.

Finally, we reserve an element $y_0\mid R$ and append the elements of $Ry_0^{-1}$ to $U_1U_2$ one by one.
We keep an integer interval $I$ such that the subsequence sums, including zero, contain $v_1+v_2+ig+H$ for every $i\in I$.
Initially $I=[-b_0w,b_0w]\cap\mathbb Z$.
When an element $y$ is appended to a sequence $V'$, we have $\Sigma_0(V'\cdot y)=\Sigma_0(V')\cup(\Sigma_0(V')+y)$.
Since $y\in z(y)g+H$, we may replace $I$ by $I\cup(I+z(y))$.
This is an integer interval of cardinality $|I|+|z(y)|$, since $|z(y)|<2b_0w+1\le |I|$.
The number of distinct cosets indexed by the new interval is $\min\{q,|I|+|z(y)|\}$.
If it were $q$, the subsequence sums would contain $-y_0$, contrary to the zero-sum freeness of $V$.
It follows that $2b_0w+1+\sum_{y\mid Ry_0^{-1}}|z(y)|<q$.
Replacing $U$ by $U\cdot y_0$ yields $TU^{-1}=Ry_0^{-1}$ with $|U|=O(m\log^2 n)$, as required.
\end{proof}

\section{Integer representatives of the whole sequence}\label{sec:restore}

For $H\le G_1\le G$, let $h=|H|$ and $q=|G_1|/h$.
For each generator of $G_1/H$ we specify one representative $g\in G_1$.
We label the colors by $H$, so a part of size $j$ and color $c\in H$ represents $jg+c$ for $1\le j<q$.
This only uses the cosets of $H$ and requires no direct sum decomposition of $G_1$.
For a sequence $D$ of these elements with positive weights $j$, let $\wt(D)$ denote the sum of its weights.

\begin{proposition}\label{prop:restore}
For some absolute $c>0$, all but $O(e^{-cn^{2/5}}p(n))$ minimal zero-sum sequences $S$ over $G\setminus\{0\}$ have the following property.
There exist a subgroup $H\le G$ of order $h<n^{2/5}$ and a generator $g+H$ of $G/H$ such that the assertions below hold.
Let $q=n/h$ and $t=\lfloor n^{9/20}/h\rfloor$.
There is a function $z\colon\supp(S)\to\mathbb Z$ such that $y\in z(y)g+H$ and $|z(y)|<q/2$ for every $y\mid S$, and
\begin{equation}\label{eq:signed}
 \sum_{y\mid S}z(y)=q,\qquad
 d=\sum_{\substack{y\mid S\\z(y)<0}}|z(y)|<2t.
\end{equation}
In particular, the sum of the positive weights is $q+d$, and the elements of weight zero form a zero-sum free sequence over $H$.
\end{proposition}
\begin{proof}
We first bound the number of sequences for which the construction in Lemma~\ref{lem:structure} yields too few small colored parts.
For each $S$, removing one element yields a zero-sum free sequence $T$.
The removed element equals $-\sigma(T)$.
For each $T$ we use one choice of the data in Lemma~\ref{lem:structure}.
For the subsequence $U$ in that lemma there are $\exp(O(m\log^3 n))$ possibilities, since $|U|=O(m\log^2 n)$.
If $|\supp(TU^{-1})|\le m\log^2 n$, then the support and multiplicities of $TU^{-1}$ have at most $\exp(O(m\log^3 n))$ possibilities, since each multiplicity is less than $n$.
Together these account for $\exp(O(n^{1/3}\log^3 n))=O(e^{-cn^{2/5}}p(n))$ sequences by Lemma~\ref{lem:ratio}.

In the other case of Lemma~\ref{lem:structure}, let $H,G_1,g,q$ be as in that lemma and let $h=|H|\le n/m$.
Let $V_0$ be the subsequence of $TU^{-1}$ consisting of all elements not in $H$.
Replacing each $y\mid V_0$ with $z(y)<0$ by $-y$ yields a sequence $D$ with positive weights $|z(y)|<q/m$ and total weight $W=\wt(D)<q$.
Thus $D$ corresponds to an $h$-colored partition of $W$.

For each $D$ there are at most $|G_1|$ possibilities for $V_0$.
We adapt the change of signs in Liu \cite[Sections~9--10]{Liu} by numbering the positions of $D$ once, distinguishing equal elements.
Every possible $V_0$ is obtained by negating the elements at some set $I$ of these positions.
For a position set $J$, let $D_J$ and $(V_0)_J$ denote the subsequences in the corresponding positions.
The positions in $J\setminus I$ contribute with positive sign and those in $J\cap I$ with negative sign, whence
\begin{equation}\label{eq:flip}
 \sigma((V_0)_J)=\sigma(D_{J\triangle I})-\sigma(D_I),
\end{equation}
where $\triangle$ denotes symmetric difference.
If $\sigma(D_K)=\sigma(D_I)$, then $(V_0)_{K\triangle I}$ has sum zero.
Since $V_0$ is zero-sum free, we have $K=I$.
Thus distinct admissible sets $I$ yield distinct sums $\sigma(D_I)\in G_1$.
Forgetting the numbering cannot increase the number of sequences.

Every subgroup of $G$ has a generating set of size at most $\lfloor\log_2 n\rfloor$, since each new generator not in the subgroup generated so far increases the order by a factor of at least two.
Thus there are $\exp(O(\log^2 n))$ possibilities for $G_1,H$ together, and at most $n^2$ for the quotient generator and $\sigma(D_I)$.
The sequence $T$ is determined by $V_0$, the entire sequence $U$ and the subsequence consisting of all elements of $TU^{-1}$ in $H$.
Since $\sqrt h\le\sqrt{n/m}\le n^{1/3}$, the bound for $U$ and \eqref{eq:kernel} show that the number of ways to recover $S$ from a colored partition is at most
\begin{equation}\label{eq:recover}
 \exp\bigl(O(n^{1/3}\log^3 n)\bigr).
\end{equation}
If $G_1<G$, then $hW<|G_1|\le n/2$ and \eqref{eq:crude} bounds the number of partitions for each choice of $h$ by $(n+1)e^{2a\sqrt{n/2}}$.
Suppose henceforth that $G_1=G$ and let $u=ah/\sqrt n$.
For $h\ge n^{2/5}$, by \eqref{eq:euler},
\[
 \sum_{W\le q}p_h(W)\le e^{uq}P(e^{-u})^h
 \le\exp\bigl(2a\sqrt n-\tfrac13 n^{2/5}\bigr),
\]
since $\tfrac h2\log(1+2/u)\ge h/(u+2)\ge\tfrac13\min\{h,\sqrt n/a\}\ge n^{2/5}/3$ for large $n$.
For $W\le9q/10$, we have $p_h(W)\le e^{2a\sqrt{9n/10}}$ by \eqref{eq:crude}.
Since $n^{1/3}\log^3 n=o(n^{2/5})$, all three bounds contribute $O(e^{-cn^{2/5}}p(n))$ for $0<c<1/3$ by Lemma~\ref{lem:ratio}, even after multiplication by \eqref{eq:recover} and summation over $h$ and $W$.

Suppose that $h<n^{2/5}$ and $W>9q/10$.
Among the $ht$ colored parts of sizes $1,\ldots,t$, we may assume that at most $ht/100$ are absent from $D$.
Indeed, forbidding a specified colored part of size $j\le t$ introduces the factor $1-e^{-uj}\le ut$ in the product at $e^{-u}$.
Summing over the sets of forbidden parts, the number of partitions of weight at most $q$ missing at least $ht/100$ of these parts is at most
\begin{equation}\label{eq:missing}
 e^{uq}P(e^{-u})^h\,2^{ht}(ut)^{ht/100}.
\end{equation}
Since $n^{9/20}-h<ht\le n^{9/20}$, we have $ht\sim n^{9/20}$ and $t\ge n^{1/20}-1$ uniformly for $h<n^{2/5}$.
Also $ut\le a n^{-1/20}$.
Thus the logarithm of the last two factors in \eqref{eq:missing} is at most $-c' n^{9/20}\log n$ for an absolute $c'>0$ and sufficiently large $n$.
This absorbs \eqref{eq:recover}, so the number excluded is $O(e^{-cn^{2/5}}p(n))$.

To locate the sums with at most one representation in $D$, we adapt the interval argument of Liu \cite[Sections~9--10]{Liu}.
We count representations by sets of positions, which may intersect.

\medskip
\noindent\textbf{Claim.}
\emph{Suppose that $9q/10<W<q$, that every weight of $D$ is less than $q/m$ and that at most $ht/100$ of the $ht$ colored parts of sizes $1,\ldots,t$ are absent from $D$.
For each integer $2t\le j\le W-2t$ and each $y\in jg+H$ there are at least two distinct sets $J$ of positions of $D$ such that}
\begin{equation}\label{eq:twice}
 \wt(D_J)=j\qquad\text{and}\qquad \sigma(D_J)=y.
\end{equation}
\begin{proof}[Proof of the claim]
\renewcommand{\qedsymbol}{$\diamond$}
Let $D_1\mid D$ contain one element of each color and size present in the interval $[\lceil t/2\rceil,t]$ and no other elements.
Let $j$ be an integer with $6t/5\le j\le9t/5$ and let $y\in jg+H$.
The integers $i$ with $i,j-i\in[\lceil t/2\rceil,t]$ form the interval
\[
 [\max\{\lceil t/2\rceil,j-t\},\min\{t,j-\lceil t/2\rceil\}]\cap\mathbb Z.
\]
Since $j-t\ge t/5$ and $2t-j\ge t/5$, it contains at least $t/5-2$ integers.
For each $i$ there are $h$ ordered pairs $(x,y-x)$ with $x\in ig+H$ and $y-x\in(j-i)g+H$.
Each absent colored part excludes at most two ordered pairs, since either member determines the other.
We exclude all pairs with $i=j-i$, losing at most $h$ ordered pairs, so the two sizes in any remaining pair are different.
Each remaining pair uses two distinct positions of $D_1$, and only the two orders of these positions yield the same position set.
The number of unordered pairs of distinct elements of $D_1$ satisfying \eqref{eq:twice} is therefore at least
\[
 \tfrac12\bigl((t/5-2)h-2ht/100-h\bigr)>2
\]
for sufficiently large $n$, since $t\to\infty$ uniformly in $h$.

We extend the interval $[\lceil6t/5\rceil,\lfloor9t/5\rfloor]$ by appending elements of $DD_1^{-1}$.
Suppose that \eqref{eq:twice} holds throughout an integer interval and we append an element $x\in ig+H$ of weight $i$.
For each $j$ in the interval and $y\in (j+i)g+H$, we have $y-x\in jg+H$.
Adjoining the new position to two distinct representations of $y-x$ of weight $j$ yields two distinct representations of $y$ of weight $j+i$.
The old representations persist, so the interval extends by $i$ on the right whenever $i$ does not exceed its cardinality.
First we append all elements of weight in $[t/4,t/2)$.
There are at least $h(t/4-2)-ht/100\ge ht/5$ such elements, and their weights are smaller than the initial interval length.
The resulting interval has length at least $ht^2/20$.
Uniformly in $h$, we have $ht^2\sim n^{9/10}/h$ and $q/m\le n^{2/3}/h$.
Thus each remaining weight is less than $q/m<ht^2/20$ and we may append the remaining elements in any order.
Since $D_1$ contains at most $ht$ elements of weight at most $t$, the final right endpoint is
\[
 \lfloor9t/5\rfloor+W-\wt(D_1)\ge W-ht^2.
\]
Hence \eqref{eq:twice} holds on $[2t,W-ht^2]$.
Complementing the position sets changes the weight $j$ to $W-j$ and the sum $y$ to $\sigma(D)-y$, a bijection from $jg+H$ onto $(W-j)g+H$.
Thus \eqref{eq:twice} also holds on $[ht^2,W-2t]$.
Since $ht^2/q\le n^{-1/10}$ and $W>9q/10$, the two intervals overlap and cover $[2t,W-2t]$.
\end{proof}

It remains to determine the weights of the elements of $E=SV_0^{-1}$.
Let $d_0=\wt(D_I)$.
The uniqueness of the representation of $\sigma(D_I)$ and \eqref{eq:twice} imply $d_0<2t$ or $W-d_0<2t$.
In the latter case we replace $g+H$ by $-g+H$.
Each $z(y)$ on $V_0$ changes sign, $D$ becomes $-D$, $I$ becomes its complement and $d_0$ becomes $W-d_0$.
The weights depend only on the quotient generator, so the representative specified for $-g+H$ need not be $-g$.
Negation maps the two representations of $y\in jg+H$ to two representations of $-y\in -jg+H$ with the same weight.
Replacing both $D$ and $I$ in this way preserves \eqref{eq:flip}, since negating $-D$ on the complementary set again yields $V_0$.
Thus we may assume that $0\le d_0<2t$.

We now use the claim for all subsequences of $E$.
For every $F\mid E$, there is at most one set of positions $J$ of $V_0$ with $\sigma((V_0)_J)=-\sigma(F)$.
Indeed, $(V_0)_JF$ would be a zero-sum subsequence of $S$, hence either empty or equal to $S$.
The empty subsequence requires $F$ and $J$ both empty, and the whole sequence requires $F=E$ and $J$ the set of all positions of $V_0$.
These cases are disjoint for any one $F$, since $E$ contains the element removed from $S$ to form $T$.
Since $J\mapsto J\triangle I$ is a bijection on the sets of positions, \eqref{eq:flip} implies that $\sigma(D_I)-\sigma(F)$ has at most one representation in $D$.
In view of \eqref{eq:twice}, its representative modulo $H$ in $[0,q)$ belongs to $[0,2t)\cup(W-2t,q)$.
Subtracting $q$ in the second interval yields a representative in $(W-q-2t,2t)$.
The length of this interval is $q-W+4t<q$ for sufficiently large $n$, since $W>9q/10$ and $t/q\le n^{-11/20}$.
Subtracting this representative from $d_0$ yields the unique integer $r(F)$ with
\[
 \sigma(F)\in r(F)g+H,\qquad d_0-2t<r(F)<d_0+q-W+2t.
\]
Since $0\le d_0<2t$ and $q-W<q/10$, the interval for $r(F)$ contains $0$ and is contained in $(-q/5,q/5)$.
For $F_1F_2\mid E$, we have $r(F_1F_2)\equiv r(F_1)+r(F_2)\pmod q$.
The absolute difference is less than $3q/5$, so equality holds in $\mathbb Z$.
Thus $r(F)=\sum_{y\mid F}r(y)$ for every $F\mid E$, including the empty sequence.

For $y\mid E$ let $z(y)=r(y)$.
Both definitions of $z(y)$ use representatives in $(-q/2,q/2)$ and therefore agree on $\supp(E)\cap\supp(V_0)$.
Let $F$ consist of all elements of $E$ of negative weight.
Since the negative weights in $V_0$ sum to $-d_0$, we have $d=d_0-r(F)<2t$ by the lower bound for $r(F)$.
Changing the signs on $I$ reduces the weight $W$ by $2d_0$.
Consequently the bounds for $r(E)$ yield
\[
 0<W-d_0-2t<W-2d_0+r(E)<q-d_0+2t<2q.
\]
Since $\sigma(S)=0$, this weight is a multiple of $q$, and hence equals $q$.
The positive weights sum to $q+d$.
In particular, the elements of weight zero form a proper subsequence of $S$ over $H$ and this subsequence is zero-sum free.
\end{proof}

If $n/\exp(G)>4$, then each cyclic quotient has order at most $\exp(G)$ and the sum in \eqref{eq:group} is empty.
The count in the proof of Proposition~\ref{prop:restore} also yields the following estimate in terms of the exponent.

\begin{proposition}\label{prop:exp}
Let $e=\exp(G)$ and $b=n/e$.
Then
\[
 \log L(G)=\log p_b(e)+O(n^{1/3}\log^3 n)
\]
with an absolute implied constant.
\end{proposition}
\begin{proof}
For the lower bound, the invariant factor decomposition yields a subgroup $H$ of order $b$ with $G/H$ cyclic of order $e$.
For one generator $g+H$, a $b$-colored partition of $e$ with all parts less than $e$ determines a sequence $V$ over $G\setminus H$.
Its projection is a minimal zero-sum sequence, since every nonempty proper subsequence has weight strictly between $0$ and $e$.
Thus $\sigma(V)\in H$.
If $\sigma(V)\ne0$, we adjoin $-\sigma(V)$ to $V$, and otherwise we keep $V$.
The additional element, when present, is nonzero and cannot alone have sum zero.
Thus a nonempty zero-sum subsequence contains all of $V$ by projection and then also the additional element if present.
The elements in $G\setminus H$ recover the partition, so $L(G)\ge p_b(e)-b\ge p_b(e)/2$, since the $b$ one-part partitions and the $b$ monochromatic partitions into ones are distinct for $e\ge2$.

For the upper bound, the small support alternative of Lemma~\ref{lem:structure} accounts for at most $\exp(O(n^{1/3}\log^3 n))$ sequences as in the proof of Proposition~\ref{prop:restore}.
In the other alternative the order $q$ of $G_1/H$ divides $e$ since $eG_1=\{0\}$, and $h=|H|\le n/q$.
Let $s=e/q$.
Since $h\le bs$, we may label the $h$ colors injectively by pairs $(i,r)$ with $1\le i\le b$ and $1\le r\le s$.
Replacing a part of size $j$ and color $(i,r)$ by a part of size $s(j-1)+r$ and color $i$ maps the partitions of weight $W<q$ injectively to $b$-colored partitions of weight at most $sW<e$.
Indeed, division of the new size minus one by $s$ recovers $j-1$ and $r-1$.
There are at most $e p_b(e)$ such partitions, since adjoining a part of size one in the first color shows that $p_b$ is nondecreasing.
Summation over $h,q\le n$ and the recovery bound \eqref{eq:recover} yield $L(G)\le p_b(e)\exp(O(n^{1/3}\log^3 n))$.
\end{proof}

\section{An expansion in finite differences}\label{sec:count}

Let $H\le G$ with $G/H=\langle g+H\rangle$ of order $q$.
Consider a sequence $S$ over $G\setminus\{0\}$ with integer weights satisfying \eqref{eq:signed} and $d<q$.
For each $y\mid S$ we require $y\in z(y)g+H$ and $|z(y)|<q/2$, and associate to $y$ the pair $(j,c)=(z(y),y-z(y)g)\in\mathbb Z\oplus H$.
Since the total weight is $q$, we have $\sigma(S)=0$ if and only if the sum of the colors is $-qg$.

Once $\sigma(S)=0$, minimality is equivalent to the absence of a nonempty subsequence of weight zero and color sum zero.
Indeed, such a subsequence is zero-sum in $G$ and is proper since $S$ has weight $q$.
Conversely, the weight of a nonempty proper zero-sum subsequence is a multiple of $q$ in $[-d,q+d]$.
Since $d<q$, either this subsequence or its nonempty complement has weight zero and hence color sum zero.
A subsequence of weight zero uses at most $\lfloor d/j\rfloor$ elements of each positive weight $j$, so only the positive weights up to $d$ enter this test.

For a finite abelian group $H$ and an integer $d\ge0$, consider the following triples of sequences $T,U,V$ over $\mathbb Z\oplus H$.
The elements of $T$ have first entry zero.
The elements of $U$ have negative first entries with sum $-d$.
The elements of $V$ have positive first entries at most $d$, with multiplicities
\[
 m_{j,c}=\mathsf v_{(j,c)}(V)\le\lfloor d/j\rfloor
 \qquad(1\le j\le d,\ c\in H).
\]
We require that $TUV$ be zero-sum free in $\mathbb Z\oplus H$.
There are only finitely many such triples, since $|T|<h=|H|$ and $|U|\le d$.
Let
\begin{equation}\label{eq:local}
 F_{H,d}(x)=
 \sum_{T,U,V} x^{\wt(V)}
 \prod_{\substack{1\le j\le d,\ c\in H\\m_{j,c}<\lfloor d/j\rfloor}}(1-x^j),
 \qquad
 \wt(V)=\sum_{j=1}^d\sum_{c\in H}j m_{j,c}.
\end{equation}
In particular $F_{H,0}(x)=Z(H)$.

For $d>0$, each summand in \eqref{eq:local} is divisible by
\begin{equation}\label{eq:vanish}
 (1-x)^{1+\lceil h(d-1)/2\rceil}.
\end{equation}
Indeed, let $-\sigma(U)=(d,c_0)$.
The part $(d,c_0)$ is absent from $V$.
On the $h(d-1)$ pairs $(j,c)$ with $1\le j<d$ the map $(j,c)\mapsto(d-j,c_0-c)$ is an involution.
For each orbit of size two at least one of the two parts is absent, since otherwise the two parts together with $U$ have sum zero.
For an orbit of size one we have $2j=d$, and the multiplicity of $(j,c)$ is at most one, strictly less than $\lfloor d/j\rfloor=2$.
Thus each orbit supplies a factor $1-x^j$ indexed by a different pair $(j,c)$, in addition to $1-x^d$.
There are at least $\lceil h(d-1)/2\rceil$ orbits, and each factor is divisible by $1-x$.

For $r\ge0$ define the integer
\begin{equation}\label{eq:br}
 b_r(H)=[y^r]\sum_{d=0}^{2r}(1-y)^{-d}F_{H,d}(1-y).
\end{equation}
By \eqref{eq:vanish}, no $d>2r$ can contribute to the power $y^r$.
In particular $b_0(H)=Z(H)$ and $b_1(H)=h$.
For the latter equality only $d=1$ can contribute.
If $T$ is nonempty, an element $(0,c)$ of $T$ has $c\ne0$, and both $(1,c_0)$ and $(1,c_0-c)$ must be absent from $V$.
If $T$ is empty, for each of the $h$ choices of $U$ all colors at size one except $c_0$ are allowed.
Their factors in the sum over $V$ are $x+(1-x)=1$, so these triples contribute $h(1-x)$ to $F_{H,1}(x)$.
Hence $[y](1-y)^{-1}F_{H,1}(1-y)=h$.

\begin{theorem}\label{th:expansion}
Let $k$ be a positive integer.
Uniformly over all finite abelian groups $G$ of order $n$, we have
\begin{equation}\label{eq:expansion}
 L(G)=\sum_{\substack{H\le G,\ h\le k\\G/H\ {\rm cyclic}}}
 \frac{\varphi(q)}{h}
 \sum_{\substack{r\ge0\\h-1+2r<k}} b_r(H)\nabla^r p_h(q)
 +O_k\bigl(n^{1-k/4}p(n)\bigr).
\end{equation}
Both the implied constant and the lower bound on $n$ depend only on $k$.
\end{theorem}
\begin{proof}
We first restrict the count to $h\le k$ and bounded $d$.
By Proposition~\ref{prop:restore} we may count sequences satisfying \eqref{eq:signed}, with an error $O_k(n^{1-k/4}p(n))$.
For upper bounds we count all choices of $H$ and of the generator $g+H$ of $G/H$, including both orientations.
There are at most $n$ such choices in total by \eqref{eq:characters}.
For each generator, the elements of positive weight form a colored partition of $q+d$.
Each element $-jg+c$ of weight $-j<0$ corresponds to a part of size $j$ and color $c$, so the negative weights with their colors determine a colored partition of $d$.
The two colored partitions determine all elements of $S$ not in $H$.
The elements in $H$ have at most $\exp(O(\sqrt h\log(2h)))$ possibilities by \eqref{eq:kernel}.
In particular, we need no count of the subsequences used to obtain \eqref{eq:signed}.

Let $S_-$ consist of all elements of $S$ of negative weight, and let $u=ah/\sqrt n$.
For $d>0$, let $y=-\sigma(S_-)\in dg+H$.
No subsequence of the elements of positive weight can have weight $d$ and sum $y$.
Indeed, adjoining $S_-$ to such a subsequence would yield a nonempty zero-sum subsequence of $S$ with a complement of weight $q$.
In particular, the colored part of size $d$ corresponding to $y$ is absent.

Let $D=100(k+4)$.
We bound the contribution from $D\le d<2t$, where $t=\lfloor n^{9/20}/h\rfloor$.
For each integer $1\le i<d/2$, we pair every $x\in ig+H$ with $y-x\in(d-i)g+H$.
These $h\lfloor(d-1)/2\rfloor$ pairs of colored parts are disjoint, since the smaller sizes are distinct for different $i$, and $x\mapsto y-x$ is a bijection for each $i$.
At least one part of each pair is absent.
For each $s\ge d$, removing one part of each kind maps the colored partitions of $s$ containing both bijectively onto the colored partitions of $s-d$.
Thus forbidding both parts to occur together multiplies the series at $e^{-u}$ by $1-e^{-ud}$, and these factors multiply since the pairs are disjoint.
By \eqref{eq:euler} and $1-e^{-ud}\le ud\le2a n^{-1/20}<1$, the number of admissible colored partitions of $q+d$ for each $S_-$ is at most
\[
 e^{u(q+d)}P(e^{-u})^h(1-e^{-ud})^{h\lfloor(d-1)/2\rfloor}
 \le e^{2a\sqrt n+ud}(ud)^{hd/4}.
\]
By \eqref{eq:crude}, the number of possibilities for $S_-$ is at most $p_h(d)\le e^{2a\sqrt{hd}}$.
Together with the elements in $H$, this contributes a factor $\exp(O(hd))$.
Since
\[
 \frac{hd}{4}\log(ud)+O(hd)
 \le-\frac{hd}{80}\log n+O(hd)\le-\frac{hd}{100}\log n
\]
for sufficiently large $n$, summing over the at most $n$ values of $d$ and $n$ choices in \eqref{eq:characters} yields at most
\[
 n^2e^{2a\sqrt n}n^{-D/100}=O_k(n^{1-k/4}p(n))
\]
sequences by Lemma~\ref{lem:ratio}.

For $0\le d<D$ and $h>k$, the choices of $S_-$ and the elements in $H$ number at most $\exp(2a\sqrt{hd}+O(\sqrt h\log(2h)))=\exp(O_k(h))$ by \eqref{eq:crude} and \eqref{eq:kernel}.
Since $h<n^{2/5}$, we have $u\le a n^{-1/10}$ and $ud\le1$ for sufficiently large $n$.
By Lemma~\ref{lem:color}, for each $H,g+H$ the number of sequences summed over $d<D$ is at most
\[
 p(n)b_*^h h^2\left(\frac{h}{\sqrt n}\right)^{(h-1)/2}
 \ll_k n^{-k/4}p(n)
\]
for some $b_*>1$ depending only on $k$.
Indeed, for $k<h\le5k$ the assertion follows from $(h-1)/4\ge k/4$.
For $h\ge5k+1$ the factor after $p(n)$ is at most $b_*^h h^2n^{-(h-1)/20}$.
The ratio of two consecutive values of this bound is at most $4b_*n^{-1/20}<1$ for large $n$, and its value for $h=5k+1$ is $O_k(n^{-k/4})$.
Summing over the choices in \eqref{eq:characters} yields the required error.

For the rest of the proof let $h\le k$ and $0\le d<D$.
For each $H,g+H$ we count the choices of $T,U$ and a colored partition of $q+d$ satisfying the test for subsequences of weight zero.
Before imposing the condition on the sum of all colors, the number of choices is
\begin{equation}\label{eq:before}
 [x^{q+d}]P(x)^h F_{H,d}(x).
\end{equation}
Indeed, the elements of weight zero and of negative weight correspond to $T$ and $U$ in \eqref{eq:local}.
For $1\le j\le d$ and $c\in H$, truncating the multiplicity of $(j,c)$ at $\lfloor d/j\rfloor$ determines $V$.
Every nonempty subsequence of weight zero uses at most $\lfloor d/j\rfloor$ parts of each size $j>0$, so any such subsequence with color sum zero still exists after truncation.
The converse holds since truncation only reduces multiplicities.
If $m_{j,c}<\lfloor d/j\rfloor$, the required multiplicity is exactly $m_{j,c}$, and the factor in the series is $x^{jm_{j,c}}$.
Otherwise every multiplicity at least $m_{j,c}$ is possible and the factor is $x^{jm_{j,c}}/(1-x^j)$.
All sizes greater than $d$ are unrestricted.
Multiplication yields \eqref{eq:before}.

We impose three restrictions on the positive parts in \eqref{eq:before}.
Every size is at most $n^{7/10}$, at most $ht/100$ colored parts of sizes $1,\ldots,t$ are absent, and some integer $j$ in $[\sqrt n,2\sqrt n]$ has total multiplicity one over all colors.
For each $H,g+H,d$, at most $O_k(n^{-k}p(n))$ choices fail these restrictions.
Indeed, the choices of $T,U$ are bounded in terms of $k$, and removing one part of size greater than $n^{7/10}$ bounds the number of such partitions by
\[
 h\sum_{n^{7/10}<j\le q+d}p_h(q+d-j)
 \le h(q+d)\exp(2a\sqrt n+ud-u n^{7/10})
\]
by \eqref{eq:euler}.
The bound for missing parts is \eqref{eq:missing} multiplied by $e^{ud}$.
For the last restriction, the series for a size $j$ evaluated at $e^{-u}$ is $(1-e^{-uj})^{-h}$.
Excluding total multiplicity one multiplies this by
\[
 1-h e^{-uj}(1-e^{-uj})^h\le1-c_k
\]
for some $c_k>0$, since $1\le h\le k$ and $a\le uj\le2ak$ in the indicated interval.
Thus for each $T,U$ the number of colored partitions failing the last restriction is at most $\exp(2a\sqrt n+ud)(1-c_k)^{\sqrt n-1}$.
All three estimates have the asserted order by Lemma~\ref{lem:ratio}.

We next impose the total sum in $G$.
For $n$ sufficiently large in terms of $k$, we have $D<2t<n^{7/10}<q/2$.
Thus the restricted choices have weights in $(-q/2,q/2)$ and satisfy \eqref{eq:signed} by construction.
Hence the pairs $(j,c)$ represent elements $jg+c$ unambiguously, and none is zero since $T$ is zero-sum free.
The total sum is $qg$ plus the sum of all colors, with $qg\in H$.
For example, in $C_{2q}$ with $H=\{0,q\}$ and $g=1$ we have $qg=q$, so the color $q$ must appear an odd number of times.
For the smallest size in $[\sqrt n,2\sqrt n]$ of total multiplicity one, all $h$ colors are possible, since this size exceeds both $d$ and $t$.
Varying that color preserves the restrictions, and precisely one choice makes the total sum zero.
Thus exactly a fraction $1/h$ of the restricted choices have sum zero in $G$.
By the equivalence proved at the beginning of Section~\ref{sec:count}, each such sequence is minimal, and every minimal zero-sum sequence with \eqref{eq:signed} for these data satisfies the test in \eqref{eq:before}.
For the prescribed $H,g+H$, the weights and colors of its elements are unique.

We show that two restricted representations of the same sequence $S$ have the same subgroup.
Denote the subgroups by $H,H'$ and the weights by $z,z'$, and let $q'=[G:H']$.
In the first representation some size $j\le t$ has more than $h/2$ colors present, since at most $ht/100$ colored parts are absent.
Every element of $H$ is the difference of two of these colors, since a subset of $H$ of size greater than $h/2$ intersects each of its translates.
Thus for each $w\in H$ there are $x,y\in\supp(S)$ with $w=x-y$.
Since $hw=0$, we have $q'\mid h(z'(x)-z'(y))$.
But $2h n^{7/10}<q'$ for sufficiently large $n$, so $z'(x)=z'(y)$ and $w\in H'$.
Interchanging the two representations yields $H=H'$.

It remains to prove uniqueness of the quotient generator.
Let $g+H$ and $g'+H$ be the two generators, with $g+H=v(g'+H)$ for a unit $v$ modulo $q$.
Then $z'(x)\equiv vz(x)\pmod q$ for every $x\mid S$.
Let $A=\{z(x):x\mid S\}\cap[1,t]$.
Since each absent size accounts for $h$ absent colored parts, $|A|\ge0.99t$.
For each integer $0\le j\le\lfloor t/2\rfloor$, we have $A\cup(A+j)\subseteq[1,t+j]$, whence $|A\cap(A+j)|\ge2|A|-t-j>0$.
Thus $j=z(x)-z(y)$ for some $x,y\in\supp(S)$.
Let $w_j=z'(x)-z'(y)$.
Then $w_j\equiv jv\pmod q$ and $|w_j|\le2n^{7/10}$.
These conditions determine $w_j$ uniquely since $q\ge n/k>6n^{7/10}$.
For $1\le j\le\lfloor t/2\rfloor$, the integer $w_j-w_{j-1}-w_1$ is divisible by $q$ and has absolute value at most $6n^{7/10}<q$.
Since $w_0=0$, it follows that $w_j=jw_1$.
For $j=\lfloor t/2\rfloor$ this yields $|w_1|\le2n^{7/10}/\lfloor t/2\rfloor\ll_k n^{1/4}$.
Consequently $|w_1z(x)|\ll_k n^{19/20}=o(q)$ uniformly for $x\mid S$.
For large $n$, the congruent integers $w_1z(x)$ and $z'(x)$ both lie in $(-q/2,q/2)$, so $z'(x)=w_1z(x)$.
Summing over $S$ yields $q=w_1q$ by \eqref{eq:signed}.
Thus $w_1=1$, and the generator, $d$ and all the colored parts agree.

We now sum \eqref{eq:before} with the factor $1/h$.
The restricted choices with sum zero count distinct sequences, and every other sequence has already been bounded by the exceptional count in Proposition~\ref{prop:restore}, the bounds for $h>k$ or $d\ge D$, or the count of choices failing a restriction.
By \eqref{eq:characters} the latter count is $O_k(n^{1-k}p(n))$ in total.
Consequently,
\begin{equation}\label{eq:truncated}
 L(G)=\sum_{\substack{H\le G,\ h\le k\\ G/H\ {\rm cyclic}}}
 \frac{\varphi(q)}h [x^q]\left(P(x)^h\sum_{d=0}^{D-1}x^{-d}F_{H,d}(x)\right)
 +O_k(n^{1-k/4}p(n)).
\end{equation}

Finally, for each $h\le k$ let $s=\lceil(k-h+1)/2\rceil$.
By \eqref{eq:br} and $D>2(s-1)$, the expansion at $x=1$ has the form
\[
 \sum_{d=0}^{D-1}x^{-d}F_{H,d}(x)
 =\sum_{r=0}^{s-1}b_r(H)(1-x)^r+(1-x)^s Q_H(x),
\]
where $Q_H(x)$ is a Laurent polynomial.
Indeed, after multiplication by $x^{D-1}$ the difference between the left side and the finite sum on the right is a polynomial divisible by $(1-x)^s$.
There are only finitely many possibilities for $Q_H$ up to isomorphism of $H$ for each $k$.
Each monomial $x^i$ in $Q_H$ contributes, apart from its constant factor,
\[
 [x^q]x^i(1-x)^sP(x)^h=\nabla^s p_h(q-i)
 \ll_k n^{-k/4}p(n)
\]
by \eqref{eq:difference}, since $h-1+2s\ge k$.
By \eqref{eq:characters} the total error is $O_k(n^{1-k/4}p(n))$.
Substitution in \eqref{eq:truncated} yields \eqref{eq:expansion}, since $0\le r<s$ is equivalent to $r\ge0$ and $h-1+2r<k$.
\end{proof}

For any $A>0$, Theorem~\ref{th:expansion} with $k=\lceil4A+4\rceil$ yields an error $O_A(n^{-A}p(n))$.
Only groups of order at most $k$ and the finite sums in \eqref{eq:local} and \eqref{eq:br} are needed to determine the integers $b_r(H)$ in this formula.

\begin{proof}[Proof of Theorem~\ref{th:count}]
For $k=4$, the summands in \eqref{eq:expansion} have $r=0$ for $1\le h\le4$ or $r=1$ for $h=1,2$.
For $h=1,2$ we have $b_0(H)=Z(H)=h=b_1(H)$, and
\[
 p_h(q)+\nabla p_h(q)=p_h(q+1)-\nabla^2 p_h(q+1).
\]
By \eqref{eq:difference}, the last difference is $O(n^{-1}p(n))$, so \eqref{eq:characters} yields \eqref{eq:group}.

For the small groups of orders three and four we determine $Z(H)$ explicitly.
In $C_3=\langle g\rangle$ the nonempty zero-sum free sequences are $g,-g,g^2,(-g)^2$.
In $C_4=\langle g\rangle$ there are three of length one, and those of length two are $g^2,(-g)^2,g\cdot(2g),(-g)\cdot(2g)$.
The only extensions to length three are $g^3$ and $(-g)^3$, since $g+g+2g=(-g)+(-g)+2g=0$.
In $C_2^2$ one may use one or two distinct nonzero elements, since the three nonzero elements sum to zero.
Including the empty sequence yields $Z(C_3)=5$, $Z(C_4)=10$ and $Z(C_2^2)=7$.
Since $C_n$ has exactly one subgroup for each order dividing $n$ and all its quotients are cyclic, \eqref{eq:four} follows.
For $G=C_n$, taking $k=2$ in \eqref{eq:expansion} yields \eqref{eq:main}, and \eqref{eq:four} reduces to \eqref{eq:shift} when $\gcd(n,6)=1$.
\end{proof}

\section{Comparison of the counts}\label{sec:comparison}

For each positive integer $b$, as $n$ tends to infinity through multiples of $b$, the upper bound in
\begin{equation}\label{eq:pb}
 p_b(n/b)\asymp_b n^{-(b-1)/4}p(n)
\end{equation}
follows from \eqref{eq:difference} with $h=b$ and $r=v=0$.
For the lower bound let $e=n/b$ and count partitions of $e$ with color totals $j_1,\ldots,j_b$ satisfying $|j_i-e/b|\le n^{3/4}$ for $i<b$.
Then $j_b=e-\sum_{i<b}j_i=e/b+O_b(n^{3/4})$ is positive for large $n$.
Taylor's formula at $e/b$ yields $\sum_{i=1}^b\sqrt{j_i}=\sqrt n+O_b(1)$, since $\sum_{i=1}^b(j_i-e/b)=0$.
By Lemma~\ref{lem:ratio}, each of the $\gg_b n^{3(b-1)/4}$ choices contributes $\prod_{i=1}^b p(j_i)\gg_b n^{-b}\exp(2a\sqrt n)$, proving \eqref{eq:pb}.
We also have $\varphi(s)/s\gg\prod_{p\mid s}p^{-1/8}\ge s^{-1/8}$, since $1-1/p\ge p^{-1/8}$ for all sufficiently large primes $p$.

\begin{corollary}\label{cor:exponent}
Let $b$ be a positive integer and let $G=C_e\oplus H_0$ have order $n$, exponent $e=n/b$ and $|H_0|=b$.
Then, as $n\to\infty$,
\begin{equation}\label{eq:relativegroup}
 L(G)=\frac{Z(H_0)}b\,|\{g\in G:\ord(g)=e\}|\,p_b(e)
 \bigl(1+O_b(n^{-\min\{b,2\}/4})\bigr).
\end{equation}
For every abelian group $G'$ of order $n$ with $\exp(G')<e$, we have
\begin{equation}\label{eq:compareexp}
 \frac{L(G')}{L(G)}\ll_b n^{-1/4}.
\end{equation}
The constants and the lower bound on $n$ depend only on $b$.
For each $b$ the power $1/4$ in \eqref{eq:compareexp} is best possible.
\end{corollary}
\begin{proof}
In \eqref{eq:expansion} with $k=b+2$ we have $q\mid e$, so $b\mid h$.
For $h=b$, a lift $g$ of a generator of $G/H$ satisfies $e\mid\ord(g)\mid\exp(G)=e$.
Thus $\langle g\rangle$ maps bijectively onto $G/H$, so $G=\langle g\rangle\oplus H$ and $H\cong H_0$ by uniqueness of the elementary divisors.
By the proof of \eqref{eq:characters}, the sum of $\varphi(e)$ over these $H$ counts the characters of order $e$.
Since each cyclic summand is isomorphic to its character group, this sum equals $|\{g\in G:\ord(g)=e\}|\ge\varphi(e)\gg_b n^{7/8}$.

We estimate the error relative to the contribution from $h=b$, $r=0$.
Each subgroup of order $h\le b+2$ lies in $\{x\in G:hx=0\}$ of size at most $hb$ by $G=C_e\oplus H_0$, so there are $O_b(1)$ such subgroups.
By $\varphi(q)\le\varphi(e)$, \eqref{eq:difference} and \eqref{eq:pb}, each remaining summand contributes $O_b(n^{-(h-b+2r)/4})$ to the relative error.
Either $h=b$ and $r\ge1$, or $h\ge2b$, so $h-b+2r\ge\min\{b,2\}$.
The main term is $\gg_b n^{7/8-(b-1)/4}p(n)$ by \eqref{eq:pb}, so the remainder in \eqref{eq:expansion} contributes a relative error $O_b(n^{-5/8})$.
This proves \eqref{eq:relativegroup}.

There are $O_b(1)$ subgroups of order $b$ with cyclic quotient, including $H_0$, so $|\{g\in G:\ord(g)=e\}|\asymp_b\varphi(e)$.
Since $\varphi(n)/b\le\varphi(e)\le\varphi(n)$ by Euler's product and $1\le Z(H_0)\ll_b1$, it follows from \eqref{eq:relativegroup} and \eqref{eq:pb} that
\begin{equation}\label{eq:boundedb}
 L(G)\asymp_b \varphi(n)n^{-(b-1)/4}p(n).
\end{equation}

Let $b'=n/\exp(G')>b$.
If $b'=b+1$, then \eqref{eq:boundedb} for $G'$ and $G$ yields $L(G')/L(G)\asymp_b n^{-1/4}$.
For every multiple $n$ of $b^2(b+1)^2$, the groups $G=C_b\oplus C_{n/b}$ and $G'=C_{b+1}\oplus C_{n/(b+1)}$ have exponents $n/b$ and $n/(b+1)$, with $C_1=\{0\}$.
This proves sharpness.
If $b'\ge b+2$, then $h\ge b'$ for every subgroup of $G'$ with cyclic quotient, so the sum in \eqref{eq:expansion} with $k=b+1$ is empty.
Hence $L(G')\ll_b n^{1-(b+1)/4}p(n)$ and \eqref{eq:boundedb} yields $L(G')/L(G)\ll_b n^{1/2}/\varphi(n)\ll_b n^{-3/8}$.
\end{proof}

For a prime $p$ and $m>k\ge2$, let $n=p^m$ and $v=p^{k-1}$.
The group $H=C_p^{k-1}\oplus C_{n/v}$ has rank $k$.
For $3\le r\le k$, Yang and Zhao \cite[Proposition~3.2]{YZ} constructed groups $G$ of order $n$ and rank $r$ with $(L(H)+1)/(L(G)+1)\to\infty$ as $m\to\infty$, uniformly in $p$.
The estimate in \cite[(3.4)]{YZ} is inconclusive for $r\in\{1,2\}$ and $k>r$.
For $r=1$, Corollary~\ref{cor:exponent} with $b=1$ yields $L(H)/L(C_n)\ll n^{-1/4}$ since $\exp(H)=n/v<n$.
For $r=2$, let $k\ge3$, $m\ge4k$, $u=p^{\lfloor m/2\rfloor}$ and $G=C_u\oplus C_{n/u}$.
Then $\log(L(H)/L(G))\asymp u\log(2n/u^2)$ uniformly in $p$ as $m\to\infty$.

For $h^2\mid n$ and $s=n/h^2$, we show that $2a\sqrt n-\log p_h(n/h)\asymp h\log(2s)$.
By Lemma~\ref{lem:ratio}, $2a\sqrt s-\log p(s)\ll\log(2s)$ for $s\ge1$.
Partitioning $s$ independently in each color yields $p_h(n/h)\ge p(s)^h$, proving the upper bound.
For $x=a/\sqrt s$ we have $xn/h+ha^2/x=2a\sqrt n$.
Thus $p_h(n/h)\le e^{xn/h}P(e^{-x})^h$ and \eqref{eq:euler} yield $2a\sqrt n-\log p_h(n/h)\ge\tfrac h2\log(1+2\sqrt s/a)\gg h\log(2s)$.
Since $m\ge4k$, we have $u^2\mid n$, $v^2\mid n$, $n/\exp(G)=u\ge n^{2/5}$ and $n/\exp(H)=v\le n^{1/4}$.
By Proposition~\ref{prop:exp} and the bound for $h=v$, we have $\log(L(H)/L(G))=2a\sqrt n-\log p_u(n/u)+o(u)$, since $v\log n+n^{1/3}\log^3 n=o(u)$ uniformly in $p$ by $n\ge2^m$.
The estimate for $h=u$ proves the assertion.

\begin{proof}[Proof of Corollary~\ref{cor:answers}]
For even $n$, \eqref{eq:pb} and $\varphi(n/2)\gg n^{7/8}$ yield $\varphi(n/2)p_2(n/2)\gg n^{5/8}p(n)$.

For all $n$, by \eqref{eq:main},
\begin{equation}\label{eq:relative}
 \frac{L(n)}{np(n)}=\frac{\varphi(n)}n+O(n^{-1/4}).
\end{equation}
If $2\mid n$ or $3\mid n$, then $\varphi(n)/n\le 2/3$, so $L(n)<np(n)$ for all sufficiently large such $n$.
For $\gcd(n,6)=1$, by \eqref{eq:shift} and Lemma~\ref{lem:ratio},
\[
 \frac{L(n)}{np(n)}=\frac{\varphi(n)}n\left(1+\frac{a}{\sqrt n}\right)+O(n^{-1}).
\]
For a prime $n$ we have $\varphi(n)/n=1-1/n$, and for the square of a prime we have $\varphi(n)/n=1-1/\sqrt n$.
Thus the ratio $L(n)/(np(n))$ is $1+a/\sqrt n+O(n^{-1})$ in the first case and $1+(a-1)/\sqrt n+O(n^{-1})$ in the second.
Both exceed one for sufficiently large $n$, since $a>1$.
If $n=pq$ with distinct primes $p,q$, then $n-\varphi(n)=p+q-1\ge2\sqrt n-1$.
Hence $L(n)/(np(n))\le1+(a-2)/\sqrt n+O(n^{-1})<1$ for sufficiently large $n$, since $a<2$.
If $n$ has at least three prime factors counted with multiplicity, its smallest prime divisor is at most $n^{1/3}$, whence $\varphi(n)/n\le1-n^{-1/3}$.
This also yields $L(n)<np(n)$ for sufficiently large $n$.

Finally, \eqref{eq:relative} implies $L(n)=O(np(n))$ and $L(n)/(np(n))\to1$ along the primes.
By Lemma~\ref{lem:ratio}, $np(n)\sim e^{2a\sqrt n}/(4\sqrt3)$.
Consequently $B=2a=\pi\sqrt{2/3}$ is admissible in Question~2 and no smaller value is admissible.
Increasing the multiplicative constants covers all $n\ge2$.
\end{proof}

Along the primes, \eqref{eq:shift} and Lemma~\ref{lem:ratio} also yield
\[
 \lim_{\substack{n\to\infty\\ n\ {\rm prime}}}
 \frac{L(n)-\varphi(n)p(n)}{\sqrt n\,p(n)}=\frac{\pi}{\sqrt6}.
\]
Thus the error in \eqref{eq:main} cannot be replaced by $o(\sqrt n\,p(n))$ with the displayed summands unchanged.

The error in \eqref{eq:four} is also best possible with its summands unchanged.
We show that
\[
 \lim_{\substack{n\to\infty\\ n\ {\rm prime}}}
 \frac{L(n)-\varphi(n)p(n+1)}{p(n)}=\frac{3\pi^2}{2}.
\]
For the trivial group $H=\{0\}$ we compute $b_2(H)$ in \eqref{eq:br}, identifying $(j,0)$ with $j$.
For $d=1$ we have $F_{H,1}(x)=1-x$.
For $d=2$ the negative sequence consists of $-2$ or of two elements $-1$.
In both cases size two is forbidden, and we may use at most one part of size one in the first case and none in the second.
Thus $F_{H,2}(x)=(1-x^2)^2+(1-x)(1-x^2)$.
For $d=3$, size three is forbidden.
If $U$ consists of $-3$ and size one is absent, size two is unrestricted, contributing $(1-x)(1-x^3)$ after summation over $V$.
If $U$ consists of $-3$ and size one is present, its multiplicity is at most two and size two is absent.
For every other $U$ of weight $-3$, both $-1$ and $-2$ are subsequence sums, so sizes one and two are absent.
Hence $F_{H,3}(x)-(1-x)(1-x^3)$ is divisible by $(1-x)^3$.
By \eqref{eq:vanish}, $F_{H,4}(x)$ is also divisible by $(1-x)^3$.
In \eqref{eq:br} with $r=2$, the contributions from $d=1,2,3$ are therefore $1$, $2^2+2$ and $3$, so $b_2(H)=10$.

For sufficiently large primes $n$, only $h=1$ contributes in Theorem~\ref{th:expansion} with $k=5$.
Using $p(n+1)=p(n)+\nabla p(n)+\nabla^2 p(n+1)$, we obtain
\[
 L(n)-\varphi(n)p(n+1)
 =\varphi(n)\bigl(10\nabla^2 p(n)-\nabla^2 p(n+1)\bigr)
 +O(n^{-1/4}p(n)).
\]
By the estimate for the sum over $k\ge2$ in the proof of Lemma~\ref{lem:ratio} and the exact summand for $k=1$,
\[
 p(n)=\psi(n-1/24)+O(e^{a\sqrt n}),\qquad
 \psi(x)=\frac{e^{2a\sqrt x}}{4\sqrt3\,x}\left(1-\frac{1}{2a\sqrt x}\right).
\]
Differentiation yields $\psi''(x)/\psi(x)=a^2/x+O(x^{-3/2})$ as $x\to\infty$.
Since $\psi(n+v)\sim p(n)$ uniformly for $|v|\le3$, we have
\[
 \nabla^2 p(n)
 =\int_0^1\int_0^1\psi''(n-1/24-u-v)\,du\,dv+O(e^{a\sqrt n})
 \sim \frac{a^2}n p(n).
\]
The same estimate holds for $\nabla^2 p(n+1)$ by Lemma~\ref{lem:ratio}.
This proves the limit, since $\varphi(n)/n\to1$ along the primes and $9a^2=3\pi^2/2$.

\begin{proof}[Proof of Corollary~\ref{cor:comparison}]
The cyclic group is the only abelian group of order $n$ with exponent $n$, up to isomorphism.
Thus \eqref{eq:compareexp} with $b=1$ proves the first assertion.

Let $p$ be the smallest prime whose square divides $n$.
For a noncyclic group $G$ of order $n$, let $G=C_{n_1}\oplus\ldots\oplus C_{n_s}$ with $s\ge2$ and $1<n_1\mid\ldots\mid n_s$.
Every prime $\ell\mid n_1$ divides $n_s$, so $\ell^2\mid n$ and $\ell\ge p$.
Consequently $n/\exp(G)=n_1\cdot\ldots\cdot n_{s-1}\ge p$, with equality precisely when $s=2$ and $n_1=p$.
Conversely, $p^2\mid n$ implies $p\mid n/p$, so $C_p\oplus C_{n/p}$ is noncyclic and has exponent $n/p$.
By \eqref{eq:compareexp} with $b=p$, every other noncyclic group of order $n$ has a strictly smaller count for all sufficiently large $n$ depending only on $p$.

For the difference of consecutive counts we have $(n+1)p(n+1)/(np(n))=1+O(n^{-1/2})$ by Lemma~\ref{lem:ratio}.
Thus \eqref{eq:relative} at $n$ and $n+1$ yields
\[
 \frac{\delta(n)}{np(n)}
 =\frac{\varphi(n+1)}{n+1}-\frac{\varphi(n)}n+O(n^{-1/4}).
\]
Since $0<\varphi(s)/s\le1$ for all $s\ge1$, the upper limit is at most one and the lower limit is at least $-1$.
Let $y$ tend to infinity through powers of two and let $P_y=\prod_{p\le y}p$, where $p$ runs over primes.
Expanding the product $\prod_{p\le y}(1-1/p)^{-1}$ shows that $P_y/\varphi(P_y)\ge\sum_{j\le y}1/j$, whence $\varphi(P_y)/P_y\to0$.
For each positive integer $m$ the product of the primes in $(m,2m]$ divides $\binom{2m}{m}\le4^m$.
Multiplication for $m=1,2,4,\ldots,y/2$ yields $P_y\le4^{y-1}$.
For $s=P_y-1$ or $P_y+1$, all prime divisors of $s$ exceed $y$.
Their number is at most $\log s/\log y$, so
\[
 0\le 1-\frac{\varphi(s)}s\le\sum_{p\mid s}\frac1p
 \le\frac{\log s}{y\log y}=o(1).
\]
Consequently $\delta(n)/(np(n))$ tends to $1$ along $n=P_y$ and to $-1$ along $n=P_y-1$.
Since $np(n)\to\infty$, this also proves Conjecture~26 of \cite{FMPT05}.
\end{proof}

\section{The counts for small orders}\label{sec:finite}

We computed $L(n)$ for $2\le n\le64$ by enumerating zero-sum free sequences in nondecreasing order of their representatives in $[1,n-1]$.
For a nonempty such sequence $T$, let $b$ be its largest representative and let $r\in[1,n-1]$ represent $-\sigma(T)$.
If $r\ge b$, we count $T\cdot r$ once.
Indeed, a nonempty zero-sum subsequence must use the appended element, and its complement is a zero-sum subsequence of $T$, hence empty.
Conversely, removing one largest representative from a minimal zero-sum sequence recovers a unique $T$, including when the largest representative is repeated.

For completeness, the initial state is the empty sequence with $b=1$, $r=0$ and $X=\{0\}$.
At a state with $X=-\Sigma_0(T)$, the possible extensions are exactly the integers $j\in[b,n-1]$ with $j\notin X$.
The new state is
\[
 (b,r,X)\longmapsto \bigl(j,[r-j]_n,X\cup(X-j)\bigr),
\]
where $[r-j]_n$ denotes the representative in $[0,n)$.
The new sequence is zero-sum free because a zero-sum subsequence using $j$ would require $-j\in\Sigma_0(T)$.
Its length is at most $n-1$, so the recursion terminates.
Each nondecreasing sequence determines a unique path, and paths reaching the same state are counted separately.

The counts agree with \href{https://oeis.org/A096337/b096337.txt}{OEIS A096337} throughout this range.
For $2\le n\le60$ they agree with Table~2 of \cite{FMPT} after subtraction of one, except at $n=57$.
We obtain $L(57)=63\,663\,924$, whereas the table entry including the one-element sequence $0$ is $63\,662\,925$.
The discrepancy can also be detected without enumeration.
Multiplication by $7$ on $C_{57}$ has order three, since $7^3\equiv1\pmod{57}$.
The elements invariant under this automorphism are the $\gcd(6,57)=3$ solutions of $6x=0$.
Every orbit of size three has sum zero by $1+7+7^2=57$.
None of its elements is zero, so a zero-sum pair would force the third element to be zero.
Thus each such orbit forms a minimal zero-sum sequence.
An invariant minimal zero-sum sequence containing such an orbit must be precisely the orbit, since the three multiplicities are equal.
There are $(57-3)/3=18$ such orbits.
The remaining invariant sequences are the $L(3)=3$ minimal zero-sum sequences over the two nonzero elements of the subgroup of order three.
All other sequences occur in orbits of size three, so $L(57)\equiv18+3\equiv0\pmod3$, whereas $63\,662\,924\not\equiv0\pmod3$.

Using the partition numbers obtained from $\prod_{j=1}^{64}(1-x^j)^{-1}$ through degree $64$, we find
\[
 \min_{31\le n\le64}\frac{L(n)}{np(n)}
 =\frac{708818}{36\cdot17977}>1.
\]
These finite counts are independent of the proofs of Theorem~\ref{th:count} and Corollary~\ref{cor:answers}.

\section*{Acknowledgements}
This work was supported by the National Natural Science Foundation of China (Grant No. 12671389).

\section*{Declaration of generative AI and AI-assisted technologies}
The authors used a large language model during the preparation of this manuscript for assistance with mathematical exploration, checking arguments, organization and language editing.
The authors are responsible for the mathematical statements, proofs, references and final text.

\end{document}